\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,mathtools,booktabs,enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sphere Decompositions of Hypercubes and a Five-Dimensional Spherical Factorization},pdfauthor={Chea Luke Berg},pdfkeywords={hypercube, cubical complex, sphere decomposition, spherical factorization, pairwise balanced design}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\newcommand{\F}{\mathcal F_2}
\newcommand{\Fn}{\mathbb F}
\newcommand{\sk}[1]{Q_{#1}^{(2)}}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\w}[1]{\ensuremath{\mathtt{#1}}}
\DeclareMathOperator*{\dcup}{\dot{\bigcup}}
\title[Sphere decompositions of hypercubes]{Sphere Decompositions of Hypercubes and a Five-Dimensional Spherical Factorization}
\author{Chea Luke Berg}
\address{Independent Researcher, New Port Richey, Florida, USA}
\email{chealuke91@gmail.com}
\urladdr{https://orcid.org/0009-0001-5957-0898}
\date{}
\dedicatory{\upshape December 29, 2026}
\begin{document}
\begin{abstract}
We prove that, for $n\ge2$, the $2$-skeleton of the $n$-dimensional hypercube decomposes into face-disjoint spheres if and only if $n$ is odd. This proves a conjecture of Hammack and Kainen. We also disprove their second conjecture, that a decomposition into pairwise isomorphic spheres exists only when $n\equiv1$ or $3\pmod 6$: we construct a factorization of the $2$-skeleton of the $5$-cube into eight isomorphic cubical spheres, each having ten square faces. The construction uses a complementary permutation of two binary coordinates, and every square is assigned to its sphere by an explicit inverse rule. The general decomposition follows from a pairwise balanced design with at most one block of size five and all other blocks of size three. The ten-face sphere factors the $2$-skeleton in every dimension $n\equiv1$ or $5\pmod{20}$ with $n\ge5$, which gives counterexamples to the second conjecture in every dimension $n\equiv5$ or $41\pmod{60}$.
\end{abstract}
\maketitle

\section{Introduction}

The decomposition of an even graph into edge-disjoint cycles motivates a corresponding problem for cubical $2$-complexes. Square faces take the place of edges, and closed surfaces take the place of cycles. Every square must occur in exactly one surface, while edges and vertices may be shared. Requiring the surfaces to be spheres imposes an additional topological condition.

Let $\sk n$ denote the $2$-skeleton of the $n$-dimensional cube. Hammack and Kainen~\cite{HK2020} studied its decompositions into face-disjoint spheres. Following them, a \emph{sphere decomposition} is a face-disjoint union of topological $2$-spheres equal to $\sk n$, and a \emph{spherical factorization} is a sphere decomposition whose spheres are pairwise isomorphic. They proved the following.
\begin{itemize}[leftmargin=1.6em]
\item \cite[Theorem~1.1]{HK2020}: $\sk n$ is a face-disjoint union of boundaries of $3$-cubes if and only if $n\equiv1$ or $3\pmod6$.
\item \cite[Theorem~2.1]{HK2020}: if $n=5^r$, then $\sk n$ has a sphere decomposition. The spheres in their decomposition are not all isomorphic.
\item \cite[Section~3]{HK2020}: a sphere decomposition of $\sk k$ lifts to $\sk n$ whenever there is a design on $n$ points with all blocks of size $k$ and every pair of points in exactly one block. With $k=5$ this gives sphere decompositions for all $n\equiv1$ or $5\pmod{20}$.
\end{itemize}
In the same section they stated two conjectures:
\begin{enumerate}[label=(C\arabic*),leftmargin=2.8em]
\item\label{C1} $\sk n$ has a sphere decomposition for every odd $n$;
\item\label{C2} $\sk n$ has a spherical factorization if and only if $n\equiv1$ or $3\pmod6$.
\end{enumerate}
Their later paper on Eulerian $2$-complexes~\cite{HK2024} again records the existence question as open.

Two notions must be distinguished. A decomposition into boundaries of individual $3$-cubes uses six squares per sphere. A spherical factorization allows any fixed cubical sphere as the common factor. Conjecture~\ref{C2} concerns the second, wider notion.

\begin{theorem}\label{thm:main}
Let $n\ge2$. The complex $\sk n$ admits a face-disjoint decomposition into subcomplexes homeomorphic to $S^2$ if and only if $n$ is odd.
\end{theorem}

This proves \ref{C1}. For $n\equiv1,3\pmod6$ existence is due to Hammack and Kainen. They also obtained it for $n=5^r$ and for $n\equiv1,5\pmod{20}$. For all remaining odd dimensions the question was open. The following explicit form covers the whole class $n\equiv5\pmod6$.

\begin{theorem}\label{thm:fivemod6}
Let $n\equiv5\pmod6$. Then $\sk n$ decomposes into $2^{n-2}$ pairwise isomorphic spheres with ten square faces each, together with
\[
 \frac{2^{n-3}}3\left(\binom n2-10\right)
\]
boundaries of $3$-cubes.
\end{theorem}

\begin{theorem}\label{thm:five}
There is a cubical $2$-complex $L$, homeomorphic to $S^2$ and having ten square faces, such that $\sk5$ decomposes into eight face-disjoint copies of $L$. In particular, conjecture~\ref{C2} is false.
\end{theorem}

Hammack and Kainen~\cite[Theorem~2.1]{HK2020} already decomposed $\sk5$ into eight spheres: two with twelve squares, two with sixteen and four with six. The point of Theorem~\ref{thm:five} is that the eight spheres here are mutually isomorphic. The sphere $L$ also factors infinitely many higher cubes.

\begin{theorem}\label{thm:twenty}
Let $n\ge5$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $n\equiv1$ or $5\pmod{20}$, then $\sk n$ has a factorization into copies of $L$.
\item If $\sk n$ has a decomposition into spheres with ten square faces each, then $n\equiv1$ or $5\pmod{10}$.
\end{enumerate}
In particular, conjecture~\ref{C2} fails in every dimension $n\equiv5$ or $41\pmod{60}$.
\end{theorem}

\subsection*{Related work}
Kainen~\cite{Kainen} decomposed the $2$-skeleton of every odd-dimensional cube into tori and boundaries of $3$-cubes. Hammack and Kainen~\cite{HK2018} decomposed the $2$-skeleta of Platonic polytopes in all dimensions into closed surfaces whenever every edge lies in an even number of faces. In~\cite{HK2021} they factored skeleta of Platonic polytopes into canonical spheres. Euler's theorem for regular CW-complexes is the subject of~\cite{HKCW}.

\subsection*{Outline of the method}
The steps are used in the following order.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item \emph{Face records} (Section~\ref{sec:inc}). Every square is written as a pair of free coordinates together with binary values on the others. Counting squares at an edge gives the necessary condition that $n$ is odd.
\item \emph{Complementary permutation} (Section~\ref{sec:constr}). In dimension five, two $3$-cubes sharing a square are joined into a ten-face sphere. A permutation $T$ of $\{0,1\}^2$, which flips one of two coordinates according to whether they agree, chooses the second cube. A reflection $R$ of the $5$-cube produces a second, complementary family.
\item \emph{Inverse reconstruction} (Section~\ref{sec:verify}). For each square we recover the unique sphere that contains it. This proves that the eighty squares are covered exactly once.
\item \emph{Mixed-block lifting} (Section~\ref{sec:lift}). Sphere decompositions in dimensions three and five are lifted through a pairwise balanced design whose blocks have sizes three and five.
\end{enumerate}
Section~\ref{sec:inf} proves Theorem~\ref{thm:twenty}, and Section~\ref{sec:scope} states what is not proved here.

\section{Cubical incidence and face decompositions}\label{sec:inc}

\subsection{Coordinate records}
Let $X$ be a finite set of coordinates with $\abs X=n$, and write $Q_X=[0,1]^X$. The vertices are the functions $x\colon X\to\{0,1\}$. For $J\subseteq X$ and an assignment $\eta\colon X\setminus J\to\{0,1\}$, define the closed face
\begin{equation}\label{eq:face}
 C_X(J;\eta)=\{x\in[0,1]^X: x_i=\eta(i)\text{ for every }i\in X\setminus J\}.
\end{equation}
The coordinates in $J$ are \emph{free} and the others are \emph{fixed}. The dimension of the face is $\abs J$. We omit the subscript $X$ when it is understood.

The record $(J;\eta)$ determines the face, and the face determines the record: the coordinates that vary on the face are those of $J$, and the constant values of the others give $\eta$. Hence
\[
 C(J;\eta)=C(J';\eta')\iff J=J'\text{ and }\eta=\eta'.
\]
A \emph{square} is a face with $\abs J=2$; its set $J$ is called its \emph{free pair}. For a cubical complex $K$, let $\F(K)$ be its set of squares. If $E$ is a set of squares, let $\gen E$ be the subcomplex consisting of the squares in $E$ and all their edges and vertices. Then
\begin{equation}\label{eq:gen}
 \F(\gen E)=E .
\end{equation}
For $n\ge2$ every vertex and every edge of $Q_X$ lies in a square, so
\begin{equation}\label{eq:skel}
 Q_X^{(2)}=\gen{\F(Q_X)} .
\end{equation}

\begin{definition}\label{def:dec}
A \emph{sphere decomposition} of $Q_X^{(2)}$ is a finite family of subcomplexes $S_1,\dots,S_m$ of $Q_X^{(2)}$, each homeomorphic to $S^2$, such that
\begin{equation}\label{eq:dec}
 \F(Q_X)=\dcup_{r=1}^{m}\F(S_r).
\end{equation}
It is a \emph{spherical factorization} if all $S_r$ are isomorphic to one cubical complex. An isomorphism of cubical complexes is a bijection of cells that preserves dimension and incidence.
\end{definition}

The disjointness in \eqref{eq:dec} concerns squares only; the spheres may share edges and vertices. By \eqref{eq:skel}, the spheres in a decomposition also cover all edges and vertices.

\subsection{Counts and the necessary condition}

\begin{lemma}\label{lem:count}
The cube $Q_X$ has $\binom n2 2^{n-2}$ squares, and every edge lies in exactly $n-1$ squares.
\end{lemma}
\begin{proof}
A square is given by a free pair, for which there are $\binom n2$ choices, and by binary values on the other $n-2$ coordinates. Distinct records give distinct squares, which proves the first statement. Let an edge have free coordinate $i$. A square containing it has free pair $\{i,j\}$ for some $j\ne i$, and the edge determines all values outside $\{i,j\}$. So there is exactly one such square for each of the $n-1$ choices of $j$.
\end{proof}

\begin{lemma}\label{lem:odd}
If $n\ge2$ and $\sk n$ has a sphere decomposition, then $n$ is odd.
\end{lemma}
\begin{proof}
Let $S$ be one of the spheres, let $\varepsilon$ be an edge of $S$, and let $k$ be the number of squares of $S$ that contain $\varepsilon$. We claim that $k=2$. A small closed neighborhood in $S$ of a point $x$ in the interior of $\varepsilon$ is a cone over the link of $x$. This link consists of two points, one in each direction along $\varepsilon$, joined by $k$ arcs, one for each square. By excision and the long exact sequence, $H_2(S,S\setminus\{x\})$ is isomorphic to the first reduced homology group of the link. That group has rank $k-1$ if $k\ge1$ and is zero if $k=0$. Since $S$ is a surface, $H_2(S,S\setminus\{x\})\cong\mathbb Z$. Hence $k=2$.

Now fix an edge $\varepsilon$ of $\sk n$. By \eqref{eq:dec}, each square containing $\varepsilon$ lies in exactly one sphere, and each sphere contains either two or none of these squares. So the number of squares containing $\varepsilon$ is even. By Lemma~\ref{lem:count} this number is $n-1$, and $n$ is odd.
\end{proof}

\section{The five-coordinate complementary construction}\label{sec:constr}

In this section and the next, $X=\{a,b,c,d,e\}$. We write, for example,
\[
 C(abc;\,d=s,\,e=t)
\]
for the face with free coordinates $a,b,c$ and fixed values $d=s$, $e=t$. The order of the free letters does not matter.

\subsection{The common ten-face sphere}

\begin{lemma}\label{lem:L}
Let $U$ and $V$ be distinct $3$-dimensional faces of a cube whose intersection $F=U\cap V$ is a square. Then
\begin{equation}\label{eq:L}
 L(U,V)=\gen{(\F(U)\cup\F(V))\setminus\{F\}}
\end{equation}
is homeomorphic to $S^2$ and has ten squares. All complexes obtained in this way are isomorphic.
\end{lemma}
\begin{proof}
Each of $U$ and $V$ has six squares, and a square lying in both lies in $U\cap V=F$, so it equals $F$. Removing $F$ leaves five squares of $U$ and five of $V$, with none in common. This gives ten squares.

For the topology, consider the unit cubes $P_0=[0,1]\times[0,1]^2$ and $P_1=[1,2]\times[0,1]^2$, which share the square $F_0=\{1\}\times[0,1]^2$. The symmetries of a $3$-cube act transitively on its squares, so there are cubical isomorphisms $\varphi\colon U\to P_0$ and $\psi\colon V\to P_1$ with $\varphi(F)=\psi(F)=F_0$. The maps $\varphi|_F$ and $\psi|_F$ differ by a symmetry $\sigma$ of $F_0$, that is, $\varphi|_F=\sigma\circ\psi|_F$. The symmetry $\sigma$ extends to the symmetry $\mathrm{id}\times\sigma$ of $P_1$. Replacing $\psi$ by $(\mathrm{id}\times\sigma)\circ\psi$, we may assume $\varphi|_F=\psi|_F$. Since $U\cap V=F$ and $P_0\cap P_1=F_0$, the two maps together give a cubical isomorphism
\[
 U\cup V\longrightarrow P_0\cup P_1=[0,2]\times[0,1]^2 .
\]
It sends the ten squares in \eqref{eq:L} to the squares of $P_0$ and $P_1$ other than $F_0$. These are exactly the squares on the boundary of the box $[0,2]\times[0,1]^2$. The boundary of a box is homeomorphic to $S^2$, and its cell structure does not depend on $U$ and $V$.
\end{proof}

We write $L$ for this common complex. It has $8+8-4=12$ vertices, $12+12-4=20$ edges and $10$ squares, and $12-20+10=2$ is the Euler characteristic of the sphere.

\subsection{The complementary permutation}
Define $T\colon\{0,1\}^2\to\{0,1\}^2$ by
\begin{equation}\label{eq:T}
 T(s,t)=\begin{cases}(1-s,\,t),&s=t,\\ (s,\,1-t),&s\ne t.\end{cases}
\end{equation}
It flips the first coordinate when the two coordinates agree and the second when they differ. Explicitly,
\begin{equation}\label{eq:cycle}
 (0,0)\mapsto(1,0)\mapsto(1,1)\mapsto(0,1)\mapsto(0,0),
\end{equation}
so $T$ is a cyclic permutation of the four binary pairs. Its inverse is
\begin{equation}\label{eq:Tinv}
 T^{-1}(u,v)=\begin{cases}(u,\,1-v),&u=v,\\ (1-u,\,v),&u\ne v.\end{cases}
\end{equation}
Indeed, if $u=v$, then $(u,1-v)$ has unequal entries, and the second case of \eqref{eq:T} sends it to $(u,v)$. If $u\ne v$, then $(1-u,v)$ has equal entries, and the first case of \eqref{eq:T} sends it to $(u,v)$.

\subsection{The first family}
For $(s,t)\in\{0,1\}^2$ put
\begin{equation}\label{eq:U}
 U_{s,t}=C(abc;\,d=s,\,e=t),
\end{equation}
\begin{equation}\label{eq:V}
 V_{s,t}=\begin{cases}C(abd;\,c=0,\,e=t),&s=t,\\ C(abe;\,c=0,\,d=s),&s\ne t.\end{cases}
\end{equation}
These are distinct $3$-cubes, since their free coordinates differ. A point of $U_{s,t}$ has $d=s$ and $e=t$. Such a point lies in $V_{s,t}$ exactly when in addition $c=0$, in both cases of \eqref{eq:V}. Hence
\begin{equation}\label{eq:F}
 U_{s,t}\cap V_{s,t}=F_{s,t}:=C(ab;\,c=0,\,d=s,\,e=t),
\end{equation}
which is a square. By Lemma~\ref{lem:L},
\begin{equation}\label{eq:A}
 A_{s,t}=L(U_{s,t},V_{s,t})
\end{equation}
is isomorphic to $L$.

\subsection{The second family by reflection}
Define $R\colon Q_X\to Q_X$ by
\begin{equation}\label{eq:R}
 R(x_a,x_b,x_c,x_d,x_e)=(x_d,\,x_e,\,1-x_c,\,x_a,\,x_b).
\end{equation}
It exchanges the pairs $(a,b)$ and $(d,e)$ and reflects the coordinate $c$. It is an automorphism of the cube, and $R^2=\mathrm{id}$. Put
\begin{equation}\label{eq:B}
 B_{s,t}=R(A_{s,t}) .
\end{equation}
Since $R$ preserves incidence, each $B_{s,t}$ is isomorphic to $L$. The cubes that generate it are
\begin{equation}\label{eq:RU}
 R(U_{s,t})=C(cde;\,a=s,\,b=t),
\end{equation}
\begin{equation}\label{eq:RV}
 R(V_{s,t})=\begin{cases}C(ade;\,c=1,\,b=t),&s=t,\\ C(bde;\,c=1,\,a=s),&s\ne t,\end{cases}
\end{equation}
and their common square is $R(F_{s,t})=C(de;\,c=1,\,a=s,\,b=t)$. Table~\ref{tab:cubes} lists all eight pairs of cubes.

\begin{table}[ht]
\centering
\caption{The eight pairs of cubes. In each row the common square is removed, and the ten remaining squares form the sphere.}\label{tab:cubes}
\begin{tabular}{@{}lll@{\qquad}lll@{}}
\toprule
sphere & $U_{s,t}$ & $V_{s,t}$ & sphere & $R(U_{s,t})$ & $R(V_{s,t})$\\
\midrule
$A_{0,0}$ & $C(abc;00)$ & $C(abd;c{=}0,e{=}0)$ & $B_{0,0}$ & $C(cde;00)$ & $C(ade;c{=}1,b{=}0)$\\
$A_{0,1}$ & $C(abc;01)$ & $C(abe;c{=}0,d{=}0)$ & $B_{0,1}$ & $C(cde;01)$ & $C(bde;c{=}1,a{=}0)$\\
$A_{1,0}$ & $C(abc;10)$ & $C(abe;c{=}0,d{=}1)$ & $B_{1,0}$ & $C(cde;10)$ & $C(bde;c{=}1,a{=}1)$\\
$A_{1,1}$ & $C(abc;11)$ & $C(abd;c{=}0,e{=}1)$ & $B_{1,1}$ & $C(cde;11)$ & $C(ade;c{=}1,b{=}1)$\\
\bottomrule
\end{tabular}

\smallskip
{\small In $C(abc;st)$ the fixed values are $d=s$, $e=t$; in $C(cde;st)$ they are $a=s$, $b=t$.}
\end{table}

\section{Verification of all eighty squares}\label{sec:verify}

The eight spheres have $8\cdot10=80$ squares in total, which is the number of squares of $Q_X$. This count alone does not prove a decomposition. We show that every square lies in exactly one sphere, by recovering the sphere from the record of the square. We first treat the family $A_{s,t}$.

\subsection{Free pair \texorpdfstring{$ab$}{ab}}
Let $F=C(ab;\,c=r,\,d=u,\,e=v)$.

\emph{Case $r=1$.} Every cube $V_{s,t}$ fixes $c=0$ and contains no square with $c=1$. The cube $U_{s,t}$ contains $F$ exactly when $(s,t)=(u,v)$, and $F$ is not the removed square $F_{s,t}$, which has $c=0$. So $F\in\F(A_{s,t})$ if and only if $(s,t)=(u,v)$.

\emph{Case $r=0$.} The only $ab$ square of $U_{s,t}$ with $c=0$ is $F_{s,t}$, which is removed. It remains to consider $V_{s,t}$.
\begin{itemize}[leftmargin=1.6em]
\item If $s=t$, the cube $V_{s,t}$ has free coordinates $a,b,d$. Its two $ab$ squares have $(d,e)=(s,t)$, which is removed, and $(d,e)=(1-s,t)$, which remains.
\item If $s\ne t$, the cube $V_{s,t}$ has free coordinates $a,b,e$. Its two $ab$ squares have $(d,e)=(s,t)$, which is removed, and $(d,e)=(s,1-t)$, which remains.
\end{itemize}
By \eqref{eq:T}, the remaining square in both cases has $(d,e)=T(s,t)$. So $F\in\F(A_{s,t})$ if and only if $T(s,t)=(u,v)$, that is, $(s,t)=T^{-1}(u,v)$. Since $T$ is a permutation, there is exactly one such sphere.

\subsection{Free pairs \texorpdfstring{$ac$ and $bc$}{ac and bc}}
No cube $V_{s,t}$ has $c$ free. A square with free pair $ac$ or $bc$ and fixed values $d=u$, $e=v$ lies in $U_{s,t}$ exactly when $(s,t)=(u,v)$, and it is not the removed square, whose free pair is $ab$. So it lies in $A_{u,v}$ and in no other $A_{s,t}$.

\subsection{Free pairs \texorpdfstring{$ad$, $bd$, $ae$, $be$}{ad, bd, ae, be}}
No cube $U_{s,t}$ has $d$ or $e$ free, and every $V_{s,t}$ fixes $c=0$. So no such square with $c=1$ lies in the first family. Let $c=0$.
\begin{itemize}[leftmargin=1.6em]
\item \emph{Free pair $ad$ or $bd$, with $e=v$.} A cube $V_{s,t}$ with $d$ free has $s=t$ and equals $C(abd;\,c=0,\,e=t)$. It contains the square exactly when $t=v$, and then $s=v$. The square lies in $A_{v,v}$ only.
\item \emph{Free pair $ae$ or $be$, with $d=u$.} A cube $V_{s,t}$ with $e$ free has $s\ne t$ and equals $C(abe;\,c=0,\,d=s)$. It contains the square exactly when $s=u$, and then $t=1-u$. The square lies in $A_{u,1-u}$ only.
\end{itemize}
None of these squares is removed, since their free pairs are not $ab$.

\subsection{The first family}
No cube $U_{s,t}$ or $V_{s,t}$ has both coordinates of $cd$, $ce$ or $de$ free. Let $\mathcal P_A$ be the set of squares whose free pair is $ab$, $ac$ or $bc$, together with the squares whose free pair is $ad$, $ae$, $bd$ or $be$ and which have $c=0$. The preceding subsections prove
\begin{equation}\label{eq:PA}
 \mathcal P_A=\dcup_{(s,t)\in\{0,1\}^2}\F(A_{s,t}).
\end{equation}
As a check, $\abs{\mathcal P_A}=3\cdot8+4\cdot4=40=4\cdot10$.

\subsection{The second family and the conclusion}
The automorphism $R$ acts on free pairs by
\[
 ab\leftrightarrow de,\quad ac\leftrightarrow cd,\quad bc\leftrightarrow ce,\quad ad\leftrightarrow ad,\quad ae\leftrightarrow bd,\quad be\leftrightarrow be,
\]
and it exchanges $c=0$ and $c=1$. So $\mathcal P_B:=R(\mathcal P_A)$ consists of the squares whose free pair is $de$, $cd$ or $ce$, together with the squares whose free pair is $ad$, $ae$, $bd$ or $be$ and which have $c=1$. Applying $R$ to \eqref{eq:PA} gives
\begin{equation}\label{eq:PB}
 \mathcal P_B=\dcup_{(s,t)\in\{0,1\}^2}\F(B_{s,t}).
\end{equation}
The pairs $ab,ac,bc$, the pairs $de,cd,ce$ and the pairs $ad,ae,bd,be$ are the ten pairs of coordinates, each listed once. A square with free pair $ad$, $ae$, $bd$ or $be$ has $c$ fixed at exactly one of $0$ and $1$. Therefore
\begin{equation}\label{eq:all}
 \mathcal P_A\cap\mathcal P_B=\varnothing,\qquad \mathcal P_A\cup\mathcal P_B=\F(Q_X).
\end{equation}

\begin{table}[ht]
\centering
\caption{Coverage of the eighty squares.}\label{tab:cover}
\begin{tabular}{@{}lccc@{}}
\toprule
free pairs & first family & second family & total\\
\midrule
$ab,\ ac,\ bc$ & $24$ & $0$ & $24$\\
$de,\ cd,\ ce$ & $0$ & $24$ & $24$\\
$ad,\ ae,\ bd,\ be$ & $16$ & $16$ & $32$\\
\midrule
all ten pairs & $40$ & $40$ & $80$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:five}]
Each $A_{s,t}$ is isomorphic to $L$ by Lemma~\ref{lem:L}, and each $B_{s,t}$ is its image under an automorphism of the cube. By \eqref{eq:PA}, \eqref{eq:PB} and \eqref{eq:all}, every square of $Q_X$ lies in exactly one of these eight spheres. So $\sk5$ is a face-disjoint union of eight copies of $L$. Since $5\not\equiv1,3\pmod6$, conjecture~\ref{C2} is false.
\end{proof}

\begin{remark}
There is no conflict with the criterion for boundaries of $3$-cubes~\cite[Theorem~1.1]{HK2020}. Eighty is not divisible by six, so $\sk5$ cannot be factored into boundaries of $3$-cubes. The common factor here has ten squares.
\end{remark}

For a direct check, Table~\ref{tab:list} in the appendix lists the ten squares of each sphere.

\section{Mixed-block lifting to every odd dimension}\label{sec:lift}

\subsection{Pairwise balanced designs}
\begin{definition}
Let $K$ be a set of integers, each at least two. A \emph{pairwise balanced design} $\mathrm{PBD}(n,K)$ is a family $\mathcal D$ of subsets of an $n$-element set $X$, called \emph{blocks}, such that $\abs D\in K$ for every $D\in\mathcal D$, and every pair of distinct elements of $X$ lies in exactly one block.
\end{definition}

It is classical that a $\mathrm{PBD}(n,\{3,5\})$ exists for every odd $n$; see~\cite[Theorem~2.1(c)]{DelValleDukes} and~\cite{Handbook}. We need it only for $n\equiv5\pmod6$, and in a form with a single block of size five. This is also a standard construction; see~\cite{LindnerRodger}. We give a complete proof, so that the argument for these dimensions does not depend on an external existence theorem.

\begin{proposition}\label{prop:pbd}
For every $t\ge0$ there is a $\mathrm{PBD}(6t+5,\{3,5\})$ with exactly one block of size five.
\end{proposition}
\begin{proof}
For $t=0$ take the whole set as the only block. Let $t\ge1$ and $N=2t+1$.

\emph{Notation.} Let $Z=\{1,2,\dots,N\}$, regarded as a set of representatives modulo $N$. For $x,y\in Z$ let $x\circ y$ be the element of $Z$ congruent to $(t+1)(x+y)$ modulo $N$. Since $2(t+1)\equiv1\pmod N$, the number $t+1$ is invertible modulo $N$. Therefore
\begin{equation}\label{eq:quasi}
 x\circ y=y\circ x,\qquad x\circ x=x,\qquad j\mapsto x\circ j\ \text{is a bijection of }Z\text{ for each }x.
\end{equation}
Consequently, for fixed $x$, as $j$ runs over $Z\setminus\{x\}$, the element $x\circ j$ runs over $Z\setminus\{x\}$, taking each value once. Let $\alpha$ be the permutation of $Z$ with $\alpha(1)=1$ and $2\mapsto3\mapsto4\mapsto\cdots\mapsto N\mapsto2$.

The point set is $\{\infty_1,\infty_2\}\cup(Z\times\{1,2,3\})$, which has $2+3N=6t+5$ elements. Write $x_\ell$ for $(x,\ell)$ and call $\ell$ its level.

\emph{Blocks.} The blocks are as follows.
\begin{itemize}[leftmargin=2.8em]
\item[(B0)] $\{\infty_1,\infty_2,1_1,1_2,1_3\}$.
\item[(B1)] For $1\le i\le t$, with $p=2i$ and $q=\alpha(p)=2i+1$, the six triples
\begin{align*}
 &\{\infty_1,p_1,p_2\}, && \{\infty_1,p_3,q_1\}, && \{\infty_1,q_2,q_3\},\\
 &\{\infty_2,p_2,p_3\}, && \{\infty_2,q_1,q_2\}, && \{\infty_2,p_1,(\alpha^{-1}(p))_3\}.
\end{align*}
\item[(B2)] For each pair $x\neq y$ in $Z$, the three triples
\[
 \{x_1,y_1,(x\circ y)_2\},\qquad \{x_2,y_2,(x\circ y)_3\},\qquad \{x_3,y_3,(\alpha(x\circ y))_1\}.
\]
\end{itemize}
As $i$ runs from $1$ to $t$, the element $p$ runs over the even elements of $Z$ and $q$ over the odd elements other than $1$. The element $\alpha^{-1}(p)$ also runs over the odd elements other than $1$: it is $N$ for $p=2$ and $p-1$ for $p\ge4$.

\emph{Every pair of points lies in exactly one block.}

(1) The pair $\infty_1,\infty_2$ lies only in (B0).

(2) Consider $\infty_1$ and $x_\ell$. If $x=1$, they lie together only in (B0). If $x\ne1$, the triples of (B1) containing $\infty_1$ contain $p_1,p_2,p_3,q_1,q_2,q_3$ once each, so $x_\ell$ occurs exactly once. For $\infty_2$ and $x\ne1$, the triples of (B1) contain $p_1,p_2,p_3,q_1,q_2$ and $(\alpha^{-1}(p))_3$ once each. As $i$ varies, the last point runs over $x_3$ with $x$ odd and $x\neq1$. So again $x_\ell$ occurs exactly once.

(3) Consider $x_\ell$ and $y_\ell$ with $x\ne y$. Blocks of type (B0) and (B1) contain at most one point of each level, and a triple of type (B2) contains exactly two points of one level. So the pair lies only in the triple of type (B2) formed from $\{x,y\}$ at level $\ell$.

(4) Consider $x_1$ and $y_2$. The triples of type (B2) containing $x_1$ and a point of level $2$ are $\{x_1,j_1,(x\circ j)_2\}$ with $j\neq x$. By \eqref{eq:quasi} they contain each $y_2$ with $y\ne x$ exactly once, and never $x_2$. The blocks of type (B0) and (B1) that contain points of levels $1$ and $2$ contain the pairs $1_1,1_2$; $p_1,p_2$; and $q_1,q_2$. These are the pairs $x_1,x_2$, once for each $x\in Z$. So every pair $x_1,y_2$ lies in exactly one block.

(5) Consider $x_2$ and $y_3$. The argument is the same. Triples of type (B2) cover the pairs with $y\ne x$ once each. The blocks (B0), $\{\infty_2,p_2,p_3\}$ and $\{\infty_1,q_2,q_3\}$ cover the pairs $x_2,x_3$ once each.

(6) Consider $x_3$ and $y_1$. The triples of type (B2) containing $x_3$ and a point of level $1$ are $\{x_3,j_3,(\alpha(x\circ j))_1\}$ with $j\ne x$. Since $\alpha$ is a bijection, they contain each $y_1$ with $y\neq\alpha(x)$ exactly once, and never $(\alpha(x))_1$. The pairs $x_3,(\alpha(x))_1$ are covered once each by the other blocks: for $x=1$ by (B0), since $\alpha(1)=1$; for even $x=p$ by $\{\infty_1,p_3,q_1\}$; and for odd $x\ne1$ by $\{\infty_2,p_1,(\alpha^{-1}(p))_3\}$ with $x=\alpha^{-1}(p)$. No other block of type (B0) or (B1) contains points of levels $3$ and $1$.

All pairs have been considered. The only block of size five is (B0).
\end{proof}

\begin{example}\label{ex:eleven}
For $t=1$ we have $N=3$ and $x\circ y\equiv2(x+y)\pmod 3$, so $1\circ2=3$, $1\circ3=2$ and $2\circ3=1$, while $\alpha$ exchanges $2$ and $3$. The $16$ blocks of the resulting $\mathrm{PBD}(11,\{3,5\})$ are
\begin{gather*}
\{\infty_1,\infty_2,1_1,1_2,1_3\},\quad \{\infty_1,2_1,2_2\},\quad \{\infty_1,2_3,3_1\},\quad \{\infty_1,3_2,3_3\},\\
\{\infty_2,2_2,2_3\},\quad \{\infty_2,3_1,3_2\},\quad \{\infty_2,2_1,3_3\},\quad \{1_1,2_1,3_2\},\\
\{1_2,2_2,3_3\},\quad \{1_3,2_3,2_1\},\quad \{1_1,3_1,2_2\},\quad \{1_2,3_2,2_3\},\\
\{1_3,3_3,3_1\},\quad \{2_1,3_1,1_2\},\quad \{2_2,3_2,1_3\},\quad \{2_3,3_3,1_1\}.
\end{gather*}
They contain $10+15\cdot3=55=\binom{11}2$ pairs.
\end{example}

\subsection{Coordinate subcubes}
Let $\mathcal D$ be a $\mathrm{PBD}(n,K)$ on the coordinate set $X$. For $D\in\mathcal D$ and $\eta\colon X\setminus D\to\{0,1\}$ put
\begin{equation}\label{eq:H}
 H(D,\eta)=C_X(D;\eta).
\end{equation}
Projection to the coordinates in $D$ is a cubical isomorphism from $H(D,\eta)$ to $Q_D$.

\begin{lemma}\label{lem:lift}
The squares of these subcubes partition the squares of $Q_X$:
\begin{equation}\label{eq:lift}
 \F(Q_X)=\dcup_{D\in\mathcal D}\ \dcup_{\eta\in\{0,1\}^{X\setminus D}}\F(H(D,\eta)).
\end{equation}
\end{lemma}
\begin{proof}
Let $F=C_X(J;\tau)$ be a square, so $\abs J=2$ and $\tau\colon X\setminus J\to\{0,1\}$. There is a unique block $D$ with $J\subseteq D$. Then $X\setminus D\subseteq X\setminus J$, and we may put $\eta=\tau|_{X\setminus D}$. Every point of $F$ has the values $\eta$ outside $D$, so $F$ is a square of $H(D,\eta)$.

Suppose $F$ is also a square of $H(D',\eta')$. The coordinates in $J$ vary on $F$, so $J\subseteq D'$, and hence $D'=D$. The fixed values of $H(D,\eta')$ outside $D$ agree with those of $F$, so $\eta'=\tau|_{X\setminus D}=\eta$. Thus $F$ lies in exactly one subcube. Conversely, every square of a subcube is a square of $Q_X$.
\end{proof}

The proof gives an explicit inverse. From the record $(J;\tau)$, the pair $J$ recovers the block $D$, the restriction of $\tau$ to $X\setminus D$ recovers the subcube, and the restriction of $\tau$ to $D\setminus J$ gives the record of the square inside $Q_D$.

\begin{proposition}\label{prop:lift}
Suppose that a $\mathrm{PBD}(n,K)$ exists and that $\sk k$ has a sphere decomposition for every $k\in K$. Then $\sk n$ has a sphere decomposition. If in addition there is one cubical sphere $S$ such that, for every $k\in K$, $\sk k$ has a factorization into copies of $S$, then so does $\sk n$.
\end{proposition}
\begin{proof}
For each block $D$ and each $\eta$, transfer a decomposition of $\sk{\abs D}$ to the $2$-skeleton of $H(D,\eta)$ through the coordinate isomorphism. By Lemma~\ref{lem:lift}, each square of $Q_X$ lies in exactly one subcube $H(D,\eta)$. Inside that subcube it lies in exactly one of the transferred spheres. So the transferred spheres form a sphere decomposition of $\sk n$. The coordinate isomorphisms preserve the isomorphism type of the spheres, which gives the last statement.
\end{proof}

For designs with all blocks of one size, the first statement is the lifting of~\cite[Section~3]{HK2020}. The present form allows two block sizes at once.

\begin{proof}[Proof of Theorem~\ref{thm:fivemod6}]
Write $n=6t+5$ and take the design of Proposition~\ref{prop:pbd}. It has one block of size five. The number $r$ of blocks of size three satisfies $3r+10=\binom n2$, since each pair of points lies in one block.

A block of size three gives $2^{n-3}$ subcubes of dimension three. The $2$-skeleton of each is the boundary of a $3$-cube, which is a sphere. The block of size five gives $2^{n-5}$ subcubes of dimension five, and Theorem~\ref{thm:five} decomposes the $2$-skeleton of each into eight copies of $L$. By the proof of Proposition~\ref{prop:lift}, all these spheres together decompose $\sk n$. Their numbers are $8\cdot2^{n-5}=2^{n-2}$ copies of $L$ and
\[
 2^{n-3}r=\frac{2^{n-3}}3\left(\binom n2-10\right)
\]
boundaries of $3$-cubes.
\end{proof}

As a check, the total number of squares is
\[
 10\cdot2^{n-2}+6\cdot2^{n-3}r=2^{n-2}(10+3r)=\binom n2 2^{n-2},
\]
in agreement with Lemma~\ref{lem:count}. For $n=11$ there are $512$ copies of $L$ and $3840$ boundaries of $3$-cubes.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $\sk n$ has a sphere decomposition, then $n$ is odd by Lemma~\ref{lem:odd}. Conversely, let $n\ge3$ be odd. Then $n$ is congruent to $1$, $3$ or $5$ modulo $6$. If $n\equiv1$ or $3\pmod6$, then $\sk n$ decomposes into boundaries of $3$-cubes by~\cite[Theorem~1.1]{HK2020}. In terms of Proposition~\ref{prop:lift}, this is the lifting of the sphere $\sk3$ through a Steiner triple system, which exists for these $n$ by a theorem of Kirkman~\cite{Kirkman}. If $n\equiv5\pmod6$, then Theorem~\ref{thm:fivemod6} applies.
\end{proof}

\section{Infinitely many ten-face factorizations}\label{sec:inf}

\begin{proof}[Proof of Theorem~\ref{thm:twenty}]
(a) By a theorem of Hanani~\cite{Hanani}, a $\mathrm{PBD}(n,\{5\})$ exists for every $n\ge5$ with $n\equiv1$ or $5\pmod{20}$. By Theorem~\ref{thm:five}, $\sk5$ has a factorization into copies of $L$. Proposition~\ref{prop:lift} with $K=\{5\}$ and $S=L$ gives the result.

(b) By Lemma~\ref{lem:odd}, $n$ is odd. By Lemma~\ref{lem:count}, ten divides $\binom n2 2^{n-2}=n(n-1)2^{n-3}$. Hence five divides $n(n-1)$, so $n\equiv0$ or $1\pmod5$. Together with $n$ odd, this gives $n\equiv5$ or $1\pmod{10}$.

For the last statement, $n\equiv5\pmod{60}$ gives $n\equiv5\pmod{20}$ and $n\equiv5\pmod6$, while $n\equiv41\pmod{60}$ gives $n\equiv1\pmod{20}$ and $n\equiv5\pmod6$. In both cases $\sk n$ has a spherical factorization by (a), although $n\not\equiv1,3\pmod6$.
\end{proof}

For powers of five the design can be written down directly, and no existence theorem is needed.

\begin{corollary}\label{cor:powers}
For every $h\ge1$ the complex $\sk{5^h}$ has a factorization into copies of $L$. The dimensions $5^h$ with $h$ odd are counterexamples to~\ref{C2}.
\end{corollary}
\begin{proof}
Let $X=\Fn_5^h$, and let the blocks be the affine lines
\begin{equation}\label{eq:line}
 \ell(x,v)=\{x+\lambda v:\lambda\in\Fn_5\},\qquad v\ne0 .
\end{equation}
If $x+\lambda v=x+\mu v$, then $(\lambda-\mu)v=0$, and $\lambda=\mu$ because $v\neq0$. So every line has five points.

Let $y\ne z$ be points of $X$. The line $\ell(y,z-y)$ contains both, for $\lambda=0$ and $\lambda=1$. Suppose that $\ell(x,v)$ contains both, say $y=x+\lambda v$ and $z=x+\mu v$. Then $z-y=(\mu-\lambda)v$ with $\mu-\lambda\ne0$, so $v$ is a nonzero multiple of $z-y$. Since $y\in\ell(x,v)$, we get $\ell(x,v)=\{y+\lambda(z-y):\lambda\in\Fn_5\}=\ell(y,z-y)$. So the block containing $y$ and $z$ is unique, and the lines form a $\mathrm{PBD}(5^h,\{5\})$. Proposition~\ref{prop:lift} applies as before.

Finally, $5\equiv-1\pmod6$, so $5^h\equiv-1\equiv5\pmod6$ when $h$ is odd.
\end{proof}

Sphere decompositions in the dimensions $5^h$ are due to~\cite[Theorem~2.1]{HK2020}. The new point is that all spheres can be taken isomorphic. In dimension $n$ the number of copies of $L$ in a factorization is $\binom n2 2^{n-2}/10$; for $n=5$ this is $8$, and for $n=25$ it is $30\cdot2^{23}$.

\section{Scope}\label{sec:scope}

Conjecture~\ref{C1} is proved, and with Lemma~\ref{lem:odd} the existence question is settled in all dimensions. The ``if'' part of conjecture~\ref{C2} is a theorem of Hammack and Kainen~\cite[Theorem~1.1]{HK2020}; the ``only if'' part is false.

We do not classify the dimensions in which $\sk n$ has a spherical factorization. For the particular sphere $L$, Theorem~\ref{thm:twenty} leaves open the dimensions $n\equiv11$ or $15\pmod{20}$. For $n\equiv5\pmod6$ outside the classes $5$ and $41$ modulo $60$, we do not know whether some cubical sphere factors $\sk n$; the smallest such dimension is $n=11$. Nothing here changes the criterion for factorizations into boundaries of $3$-cubes.

\clearpage
\appendix
\section{The eight spheres of the five-cube}\label{app}

A square is written as a word in the order $abcde$, with $*$ in the two free positions. For example, $\w{{*}1{*}01}$ is the square $C(ac;\,b=1,\,d=0,\,e=1)$. The eighty words in Table~\ref{tab:list} are distinct.

\begin{table}[!ht]
\centering
\caption{The ten squares of each sphere.}\label{tab:list}
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
sphere & squares & sphere & squares\\
\midrule
$A_{0,0}$ & \w{{*}{*}010} \w{{*}{*}100} \w{{*}0{*}00} \w{{*}1{*}00} \w{{*}00{*}0} & $B_{0,0}$ & \w{{*}01{*}0} \w{{*}01{*}1} \w{{*}010{*}} \w{{*}011{*}} \w{00{*}{*}0}\\
 & \w{{*}10{*}0} \w{0{*}{*}00} \w{1{*}{*}00} \w{0{*}0{*}0} \w{1{*}0{*}0} & & \w{00{*}{*}1} \w{00{*}0{*}} \w{00{*}1{*}} \w{000{*}{*}} \w{101{*}{*}}\\[2pt]
$A_{0,1}$ & \w{{*}{*}000} \w{{*}{*}101} \w{{*}0{*}01} \w{{*}1{*}01} \w{{*}000{*}} & $B_{0,1}$ & \w{0{*}1{*}0} \w{0{*}1{*}1} \w{0{*}10{*}} \w{0{*}11{*}} \w{01{*}{*}0}\\
 & \w{{*}100{*}} \w{0{*}{*}01} \w{1{*}{*}01} \w{0{*}00{*}} \w{1{*}00{*}} & & \w{01{*}{*}1} \w{01{*}0{*}} \w{01{*}1{*}} \w{001{*}{*}} \w{010{*}{*}}\\[2pt]
$A_{1,0}$ & \w{{*}{*}011} \w{{*}{*}110} \w{{*}0{*}10} \w{{*}1{*}10} \w{{*}001{*}} & $B_{1,0}$ & \w{1{*}1{*}0} \w{1{*}1{*}1} \w{1{*}10{*}} \w{1{*}11{*}} \w{10{*}{*}0}\\
 & \w{{*}101{*}} \w{0{*}{*}10} \w{1{*}{*}10} \w{0{*}01{*}} \w{1{*}01{*}} & & \w{10{*}{*}1} \w{10{*}0{*}} \w{10{*}1{*}} \w{100{*}{*}} \w{111{*}{*}}\\[2pt]
$A_{1,1}$ & \w{{*}{*}001} \w{{*}{*}111} \w{{*}0{*}11} \w{{*}1{*}11} \w{{*}00{*}1} & $B_{1,1}$ & \w{{*}11{*}0} \w{{*}11{*}1} \w{{*}110{*}} \w{{*}111{*}} \w{11{*}{*}0}\\
 & \w{{*}10{*}1} \w{0{*}{*}11} \w{1{*}{*}11} \w{0{*}0{*}1} \w{1{*}0{*}1} & & \w{11{*}{*}1} \w{11{*}0{*}} \w{11{*}1{*}} \w{011{*}{*}} \w{110{*}{*}}\\
\bottomrule
\end{tabular}
\end{table}

\end{document}